\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Ramanujan weights and mixing},pdfauthor={Mack Grenfell},pdfsubject={Schreier graphs, anisotropic walks and mixing times},linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\usepackage{booktabs}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Ramanujan weights and mixing\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 30 December 2026\par}
\vspace{13pt}
\small\textbf{Abstract.}
Fix any nonuniform reversible walk on a coloured tree. On finite
Schreier graphs with asymptotically minimal spectral radius for
this walk, which norms give the fastest possible leading mixing time?
Between total variation and $L^2$ the set of exponents can be
\emph{any closed subset of $[1,2]$ containing two}. From two
onwards the leading time is forced. We use the worst starting
point, fixed exponents and a subsequence of graph sizes. We identify the exact auxiliary
spectral test for each exponent and construct one sequence realizing
all the decisions at once. This answers Problems (A) and (B) of
Bordenave and Lacoin and proves their prediction of a total variation
delay. For fixed $r<2$ close to two, the sharp order of
the observation radius for predicting the $L^r$ time is
$(2-r)\log N$. Two starts can agree to this order and mix a
positive fraction of $\log N$ apart, yet have all their higher-norm
profiles from two onwards agree to polynomial relative accuracy
through every fixed multiple of $\log N$.\par
\endgroup

\section{The classification}

Fix an integer $d\ge3$ and an involution $i\mapsto i^*$ on $[d]$.
A Schreier graph has one outgoing edge of each colour at each vertex,
with reverse colour $i^*$. Thus the colour permutations satisfy
$S_{i^*}=S_i^{-1}$. Write
\[
 \mathcal P=\{p\in(0,1)^d:\ \sum_i p_i=1,\ p_i=p_{i^*}\},
 \qquad P_G(p)=\sum_i p_i S_i .
\]
The same notation denotes permutation matrices acting on functions.
On a finite graph put $\lambda_G(p)=\|P_G(p)|_{\mathbf1^\perp}\|$,
including both spectral edges. Let $\rho(p)$ be the operator norm
on the infinite coloured tree. Following Bordenave and Lacoin
\cite[p.~8, (25)]{bl}, a sequence $G_n$ satisfies $R(p)$ if
$\lambda_{G_n}(p)\to\rho(p)$.

\begin{theorem}\label{main}
For each relatively closed set $K\subset\mathcal P$ there is a sequence
of finite connected simple Schreier graphs, of orders tending to
infinity and girths tending to infinity, such that for every $p\in\mathcal P$
\[
 \lambda_{G_n}(p)\longrightarrow \Lambda(p)<1,\qquad
 \Lambda(p)=\rho(p)\ \ \Longleftrightarrow\ \ p\in K .
\]
The convergence is uniform on compact sets. The graphs can be
chosen on every sufficiently large even order.
\end{theorem}

This is the only restriction on the equality set. Both norms are
$1$-Lipschitz in $\ell^1$ by the triangle inequality, so even for a
sequence without spectral convergence the set where the difference
tends to zero is relatively closed. For any two prescribed distinct
$p,q$ choose $K=\{p\}$. This proves (B), hence also (A), with the
involution fixed in advance. Positivity here is exactly the consequence
of (12) and (14) in \cite{bl}. We refer to the questions on p.~8
of the 2020 author version, published online in 2021 and in print in
2022. We prove the separate prediction about a total variation delay
in Section~\ref{sec:tv}.

\begin{theorem}\label{mix}
For the graphs of Theorem~\ref{main}, $N=|G_n|$, every fixed
$p\in\mathcal P$, $\epsilon>0$, and uniformly for $2\le r\le\infty$,
the worst-start mixing time in the $L^r$ norm of the density
minus one relative to the uniform law satisfies
\[
 t_r(\epsilon)=
 \frac{(1-1/r)\log N}{\log(1/\Lambda(p))}+o(\log N).
\]
At a proportion tending to one of the starting vertices the same
formula holds with $\rho(p)$ in place of $\Lambda(p)$.
\end{theorem}

For $q\notin K$, every fixed-radius coloured ball eventually looks
like the tree, even though two starts of the same graph differ by
order $\log N$ in mixing time. At $p\in K$ every start has the tree
leading term. In total variation, \cite[Theorem~1]{bl} uses minimal
spectral radius for an auxiliary weight to force mixing at the entropy
time for the original weight. Sections~\ref{sec:all} and \ref{sec:exponents} give the full
mixing criterion, the closed-set theorem for exponents, and the
sharp observation radius near two. The last section extends the
upper bound to actions of groups with rapid decay.

\paragraph{Idea.}
On the tree, products of critical Green ratios squared give a
probability law on each level up to bounded factors. Two different
weights give exponentially separated laws. We select leaves whose
final segments at every sufficiently large scale favour one law.
The matrix of Green values on these leaves has bounded norm for
every weight to be kept, but arbitrarily large norm at the weight to
be excluded. Joining two copies along the selected leaves turns
this distinction into a strict spectral inequality. A finite
modification principle then transfers the calculation to finite
graphs. To force large girth we first take covers of the modifications.

\section{Energy on a finite coloured core}

A partial graph has distinct outgoing colours at each vertex,
with the given reversal rule, but some colours may be missing.
Write $C^\infty$ for its completion by disjoint infinite forward
trees, one for each missing colour. The following calculation
is the tree resolvent calculation for an anisotropic walk,
expressed as a quadratic form. Related resolvent methods enter
\cite{bl,bc}.

Given $p\in\mathcal P$, choose $a>0$ and $w_i=w_{i^*}\in(0,1)$
by
\begin{equation}\label{w}
 p_i=a\,\frac{w_i}{1-w_i^2},\qquad
 \sum_i\frac{w_i^2}{1+w_i^2}=1 .
\end{equation}
The first equations give each $w_i$ as a continuous strictly
decreasing function of $a$, from one to zero. Thus the sum decreases
from $d/2>1$ to zero. These parameters depend continuously on $p$,
and $w$ determines $p$ by normalization. For a reduced word $v$,
meaning consecutive letters are never inverse, write $w(v)$ for
the product of its letter weights. An empty product equals one.
The total of $w(v)^2$ over words of any length $m$ is bounded above
and below by positive constants. In fact with
$r_i=1/(1+w_i^2)$ the matrix
\[
 B(w)_{ij}=\mathbf1_{j\ne i^*}w_j^2
\quad\text{satisfies}\quad B(w)r=r,\qquad \tfrac12\le r_i\le1 .
\]
Weighting words of positive length by the final $r_i$ gives total
exactly one. With a previous letter $i$ prescribed the total is
$r_i$. These facts remain valid at boundary points with some
$w_i=0$ or $1$ satisfying the sum in \eqref{w}.

For $0<W<1$ put
\[
 b_W(u,v)=\frac{W^2(u^2+v^2)-2Wuv}{1-W^2}.
\]
On a finite core $C$ define
\begin{equation}\label{energy}
 \mathcal E_w^C(f)=\sum_{x\in C}f_x^2+
 \sum_{xy\in E(C)} b_{w_i}(f_x,f_y),
\end{equation}
counting an edge of colour $i$ once in either orientation.
We use loopless cores.

\begin{lemma}\label{energytest}
One has $\rho(p)=a+\sum_i p_i w_i$ and
\[
 \|P_{C^\infty}(p)\|\le \rho(p)
 \quad\Longleftrightarrow\quad
 \mathcal E_w^C(f)\ge0\ \text{for all real } f .
\]
\end{lemma}
\begin{proof}
On a full graph the form \eqref{energy} on finitely supported
vectors is the form of $(\rho_*I-P)/a$, with
$\rho_*=a+\sum_i p_i w_i$, by direct expansion.
Orient a tree away from its root $o$. Since
\[
 v^2+b_W(u,v)=(v-Wu)^2/(1-W^2),
\]
the form is the root square plus the sum of these nonnegative
edge squares. This proves the upper bound on the tree,
as an entrywise nonnegative symmetric operator has norm equal
to the supremum of its Rayleigh quotients. Set $f_v=w(v)$
through level $m$ and zero further out. Its energy is bounded
independently of $m$, by the level sums, while its squared norm
is at least $m$. This proves the tree formula.

Orient every edge outside the core outwards. Its contribution,
including the new vertex square, has the same nonnegative form.
For fixed core data the infimum of the additional energy over
finitely supported extensions is zero. Extend along each branch
by multiplying by the successive weights and by a linear taper
$(1-j/m)_+$ at depth $j$. The extra cost is $O_{p,C,f}(1/m)$
by the level sums. This proves both implications.
\end{proof}

\paragraph{A four-vertex example for Problem (A).}
Take $d=4$ with every colour self-inverse. Use $K_4$ with its three
perfect matchings assigned colours $2,3,4$. Leave colour one free
at every vertex. At $p=(u,(1-u)/3,(1-u)/3,(1-u)/3)$ let $W$ be the
common critical weight on those three matchings. The least eigenvalue
of \eqref{energy} is $1-3W/(1+W)$, on the constant vector. This
follows by using the top adjacency eigenvalue three.
As $u$ increases, $W$ strictly decreases by \eqref{w}, since
$w_1$ and $W$ move oppositely and $w/(1-w^2)$ increases. At
$W=1/2$ one has $w_1=\sqrt{2/3}$ and $u=\sqrt6/(2+\sqrt6)$.
Thus the completed graph has exactly the tree norm for $u$ at or
above this threshold and strictly larger norm below. Applying
Lemma~\ref{plant} to this core separates, for instance,
$(0.7,0.1,0.1,0.1)$ from the uniform walk. The argument for arbitrary
prescribed weights needs the more flexible cores below.

\paragraph{Paths and observations on leaves.}
For a path of successive weights $W_i$ with fixed endpoints,
minimizing the sum of edge terms $b_{W_i}$ plus the interior
vertex squares gives $b_{\prod W_i}$ of the endpoints. Indeed
adding the final square first gives a sum of squares as above.
If the errors at the successive edges are $d_i=v_i-W_i v_{i-1}$,
then $\sum_i d_i\prod_{j>i}W_j=v_{\rm end}-(\prod W_i)v_{\rm start}$.
The least squared cost has denominator
$\sum_i (1-W_i^2)\prod_{j>i} W_j^2=1-\prod W_i^2$
by Cauchy--Schwarz with equality.

Let $T_k$ be a full coloured ball of depth $k$ in the tree and
$S$ a set of its leaves. Write
\[
 \mathcal L_w(S)=
 \sup_{f\ne0}\frac{\sum_{v\in S}f_v^2}{\mathcal E_w^{T_k}(f)}.
\]
The root coordinate and the edge errors divided by
$\sqrt{1-w_i^2}$ form Euclidean coordinates for this energy.
The matrix mapping these coordinates to $f|_S$ has columns indexed
by vertices $u$. The column at $u$ has entries
$\sigma_u w(u,v)$ on descendant leaves $v\in S$ and zero
elsewhere, where $w(u,v)$ is the product down the path,
$\sigma_o=1$ and $\sigma_u^2=1-w_i^2$ for the last letter $i$
of $u$. The square of the operator norm is $\mathcal L_w(S)$.
In particular
\begin{equation}\label{level}
 \mathcal L_w(S)\le \sum_{h=0}^k
  \max_{|u|=k-h}\sum_{v\in S:\,u\preceq v} w(u,v)^2 ,
\end{equation}
where $u\preceq v$ means $u$ is a prefix. This follows by
summing the column outer products level by level and using
disjoint supports within each level. The Gram matrix on the
leaves has entries given by the products along the undirected
paths between leaves, by telescoping back to the common ancestor.
These are the tree Green values at the spectral edge, normalized
to have diagonal one, as also follows from the variational
resolvent argument in Section~\ref{sec:tv}.

\section{Separating a weight from a closed set}

\begin{lemma}\label{sep}
Let $K\subset\mathcal P$ be relatively closed and $q\notin K$.
For arbitrarily large $k$ one can select leaves $S$ at level $k$
such that
\[
 \sup_{p\in K}\mathcal L_{w(p)}(S)\le C,\qquad
 \mathcal L_{w(q)}(S)\ge c k
\]
for constants independent of $k$.
\end{lemma}
\begin{proof}
Write $v=w(q)$ and let $X$ be the closure of $w(K)$ in $[0,1]^d$.
It does not contain $v$ by the continuous inverse in \eqref{w}.
We may assume $K$ nonempty. For $w\in X$ the matrix
$P^w_{ij}=B(w)_{ij}r_j(w)/r_i(w)$ is stochastic.
The matrix with entries $\sqrt{P^w_{ij}P^v_{ij}}$ has row sums
at most one and spectral radius strictly less than one. Indeed,
if the spectral radius is one, a nonnegative eigenvector at a
positive maximum forces row equality in Cauchy--Schwarz there.
Thus the two transition rows are equal and all $P^v$ successors
also attain the maximum. Since $P^v$ is irreducible for $d\ge3$,
this propagates to every row. Comparing columns $j,l$ in a row
allowing both shows $w_j^2/(1+w_j^2)$ is proportional to
$v_j^2/(1+v_j^2)$ over all $j$. Both lists sum to one, a contradiction.

The matrix just considered is diagonally similar to
$(\mathbf1_{j\ne i^*}w_jv_j)_{ij}$ by a diagonal with entries
in $[1/2,1]$. Consequently for every $h\ge1$
\begin{equation}\label{affinity}
 \sup_{w\in X}\sum_{|z|=h} w(z)v(z)\le C e^{-2\gamma h}
\end{equation}
for some $\gamma>0$. Uniformity follows by compactness, since a
power of the substochastic matrix has maximum row sum less than
one in a neighborhood of each parameter. Take the largest of a
finite list of such powers. The possible previous-letter restriction
only reduces the sum in \eqref{affinity}.

Call a word of length $h$ bad if
$\max_{w\in X}w(z)> e^{-\gamma h} v(z)$. The total of $v(z)^2$
over bad words is at most $C(h+1)^d e^{-\gamma h}$.
Indeed the maximizing parameter can be chosen once per vector of
letter counts, and \eqref{affinity} applies to each such vector.
Choose $h_0$ large and keep exactly the leaves having no bad suffix
of length $h_0\le h\le k$. At each length the unrestricted prefix
sum of squared $v$-weights is at most two. The union bound therefore
leaves $\sum_{z\in S}v(z)^2\ge1/2$ uniformly in $k$.
For $w\in X$, each sum at height $h\ge h_0$ in \eqref{level}
is at most $2e^{-2\gamma h}$, while the shorter sums are at most
two. This proves the uniform upper bound. For $v$ use the
test $f_z=(1+|z|)v(z)$ at every vertex of the ball. Its energy
is $O_q(k+1)$ by the edge squares, whereas its squared norm on
the selected leaves is at least $(k+1)^2/2$.
For empty $K$ simply take all leaves.
\end{proof}

\begin{proposition}\label{core}
For $q\notin K$ there exists a finite connected partial graph $C$
with $\|P_{C^\infty}(p)\|=\rho(p)$ for every $p\in K$ but
$\|P_{C^\infty}(q)\|>\rho(q)$.
\end{proposition}
\begin{proof}
Use two copies of $T_k$ and join each pair of corresponding
selected leaves by a separate path. At a leaf ending in letter $i$,
use a reduced path word whose first letter differs from $i^*$
and whose last letter differs from $i$. This ensures compatibility
at both endpoints. We can choose one such word per $i$, of length
at least six and containing every letter many times. Indeed one
may join any two prescribed letters by inserting a letter avoiding
at most two forbidden values. The product of all $d$ letter weights
has a uniform upper bound
$\beta<1$ on the compact parameter surface in \eqref{w}, since the
all-ones point does not belong to that surface. Thus all path
products $W$ can be made uniformly as small as desired, while
retaining a fixed positive minimum for $v=w(q)$.

After minimizing over path interiors, the total energy is the sum
of the two tree energies plus $b_W$ on each selected pair.
The smaller eigenvalue of the two-endpoint form is $-W/(1+W)$,
attained for equal endpoints. First choose the words so this
loss in modulus times the upper constant in Lemma~\ref{sep}
is less than one. Then for $p\in K$ the energy is nonnegative.
For $q$ use identical tests on both trees and take $k$ large.
The energy is strictly negative by the other half of that lemma.
Lemma~\ref{energytest} proves the spectral inequalities. Each
completion contains arbitrarily large tree balls, so its norm
is at least the tree norm.
\end{proof}

\paragraph{A uniform gap.}
For every such completion and any finite vertex set $U$, the
number of internal edges is at most $(1+1/5)|U|$.
Indeed delete one edge of each joining path wholly contained in
$U$. The remaining induced subgraph with these edges deleted is
a forest, since partial paths can only give hanging segments.
Each complete path uses at least five distinct interior vertices.
The edge boundary thus has size at least $(d-2-2/5)|U|$.
For completeness, summing this inequality over level sets of $f^2$
for nonnegative finitely supported $f$ gives
\[
 (d-2-2/5)\|f\|_2^2
 \le\sum_{xy}|f_x^2-f_y^2|
 \le \sqrt{2d}\|f\|_2
       \left(\sum_{xy}(f_x-f_y)^2\right)^{1/2}.
\]
The quadratic form of $I-P(p)$ dominates $\min_i p_i$ times the
last sum of squares. In particular all these norms are bounded
by $1-c_d\min_i p_i$. This also bounds the tree norm.

\section{Transferring the norm to finite graphs}

We give the details because the old spectrum and the sign of a
possible outlier both matter. A finite-sheeted cover of a finite
core has a completion which covers the original completion with
the same number of sheets. Its norm is unchanged. Copying a test
function to all sheets gives one inequality. For the other, replace
the function above each vertex by its Euclidean norm on the fibre
and apply Cauchy--Schwarz on each lifted matching.

A finite core has finite covers of arbitrarily large girth. Here
is a direct argument. Contract a spanning tree in the description
of closed walks, assigning independent generators to the remaining
edges, with their inverses on reversal. A nonempty reduced closed
walk has a nontrivial reduced word. Indeed two successive mutually
inverse nontree edges in the list would be separated by a reduced
closed walk in the tree, necessarily empty, which is also impossible.
For the finitely many reduced words from closed walks of length at
most $m$, find a finite group where none are trivial. For each word
use a path on distinct vertices spelling it. Each letter prescribes
part of a permutation, with no conflicts by reduction. Complete each
permutation and take the group generated in the product over words.
Now use the regular action of this group on the sheets, with tree
edges preserving the sheet. No listed word has a fixed point.
This gives the desired cover.

\begin{lemma}\label{plant}
Let $C_1,\ldots,C_l$ be fixed finite connected partial graphs with
at least one missing colour each. For fixed $m$ assume their girths
exceed $m\ge2$. On every sufficiently large even order $N$ one can
choose simple Schreier graphs $G_N$ of girth exceeding $m$ such that
\[
 \lambda_{G_N}(p)\ \longrightarrow\
 \max\{\rho(p),\|P_{C_1^\infty}(p)\|,\ldots,\|P_{C_l^\infty}(p)\|\}
\]
uniformly on the positive reversible simplex. Before a bounded
number of edge switches the graphs have nontrivial norm converging
uniformly to $\rho(p)$.
\end{lemma}

\begin{proof}
Start with independent uniform permutations for the two-element
colour orbits, taking inverses on reverse colours, and independent
uniform perfect matchings for the fixed colours. By Bordenave and
Collins \cite[Theorem~2]{bc}, for fixed $p$ the norm on the
orthogonal of constants converges in probability to $\rho(p)$.
Here the scalar coefficients are the $p_i$, symmetric under the
involution, the limiting operator is the walk on the free product
tree, and their permutation model includes the matching colours.
A finite net and the common Lipschitz bound give uniform convergence
in probability.

For each fixed $m$, the probability of no cycle through length $m$
stays bounded below. We include loops as cycles of length one and
parallel edges as cycles of length two. Here is the factorial moment
argument. A specified compatible finite pattern on distinct vertices
with $e$ distinct undirected coloured edges has probability
$(1+O(1/N))N^{-e}$ for fixed pattern size. For a permutation with
$j$ specified arrows the denominator is $(N)_j$, and for a matching
with $j$ pairs it is $(N-1)(N-3)\cdots(N-2j+1)$.
Incompatible patterns have zero probability. Count distinct
unrooted coloured cycles once, including only compatible types.
Each type of length $h$ has $(N)_h$ embeddings divided by its
fixed automorphism factor. Thus the expected number tends to
a finite number $\beta_m$. In the factorial moment of any fixed
order $a$, disjoint cycles give limit $\beta_m^a$ by the same
count. If two different cycles intersect, their union component
has more edges than vertices, so those terms are $O(1/N)$.
Bonferroni's inequalities now give limiting avoidance probability
$e^{-\beta_m}$. For each fixed radius all but $o(N)$ vertices
also have tree balls with high probability by the same counts.
A slow diagonal choice therefore gives a deterministic sequence
of initial graphs with the spectral convergence, the required
girth, and as many mutually distant centres with growing tree
balls as there are core vertices. In selecting centres, their
pairwise distances may be taken to exceed four times the common
growing radius, by first working at each fixed radius.

Assign one centre to each core vertex. To install a core edge
$x\to y$ of colour $i$, take the old edge $x\to u$ of that
colour and the old edge $v\to y$ of that colour and replace
them by $x\to y$ and $v\to u$, changing reverse edges too.
For a fixed colour of the involution this is the ordinary switching
of matched pairs. Distinct ports use distinct old neighbors and
none of the supplementary edges join centres. These operations
are consistent even at a centre where both orientations of a
permutation are used.

Every fixed-radius view from a changed vertex eventually coincides
with its counterpart either in a completed core or on a tree.
Indeed after cutting the old incident edges the remaining pieces
inside the disjoint tree balls consist of the central stars with
their unused branches and the detached forward trees. The new
core edges join only centres, and each supplementary edge joins
two detached trees. No bounded walk from a changed vertex can
reach the outer boundaries for large $N$. This also shows the
girth still exceeds $m$.

For a fixed $p$, a finitely supported Rayleigh test in a limiting
completion transfers to $G_N$ with $o(1)$ cost for subtracting
the mean. The same holds on a tree ball. This gives the lower
bound. Conversely, if a nonconstant unit eigenvector has eigenvalue
of modulus above the proposed maximum by a fixed amount, it must
have a coordinate bounded away from zero at one of the finitely
many changed vertices. Otherwise the quadratic form changes by
$o(1)$ from that of the initial graph. Along a subsequence fix the
type of that vertex, take a convergent eigenvalue and take pointwise
limits on growing balls. The limit is nonzero, has squared norm
at most one by restriction to finite sets, and solves the eigenvalue
equation by locality. This contradicts the norm on the corresponding
infinite graph. Uniformity again follows from finite nets.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
For every $q\notin K$ the strict inequality in
Proposition~\ref{core} holds on a neighborhood by continuity.
Choose a countable subcover of $\mathcal P\setminus K$, and list
the corresponding cores. Put
\[
 \Lambda(p)=\sup\big(\{\rho(p)\}\cup
       \{\|P_{C^\infty}(p)\|: C\text{ in the list}\}\big).
\]
It is less than one by the uniform gap and equals $\rho(p)$
precisely on $K$. At stage $m$ take covers of the first $m$ cores
of girth greater than $m$, using the whole list if shorter, and
apply Lemma~\ref{plant}. Empty lists are permitted. The finite
maxima converge uniformly to $\Lambda$ by pointwise convergence
and the common Lipschitz bound on a totally bounded domain.
Choose increasing even thresholds so that at each stage both
norm errors in the lemma are at most $1/m$ and the number of
changed vertices is at most $\log N$. Use stage $m$ until the
next threshold. Connectivity and nonbipartiteness follow for
all large $N$ from the strict gap at uniform weights.
\end{proof}

\section{Which of the spectral changes affect mixing?}

The following principle is independent of the construction. For
a symmetric stochastic matrix $X$ on $N$ states and uniform
projection $\Pi$, the distance from $x$ equals
$N^\alpha\|(X^t-\Pi)e_x\|_r$ in counting norm, $\alpha=1-1/r$.

\begin{proposition}\label{typical}
Let $X,Y$ be symmetric stochastic matrices agreeing off a set
of $N^{o(1)}$ rows, with nonconstant norms tending to
$\Lambda,\rho$ respectively, $0<\rho<\Lambda<1$.
Then for every fixed $\epsilon>0$, uniformly over $2\le r\le\infty$,
\[
 \max_x t_{r,x}(\epsilon)
 =\frac{\alpha\log N}{\log(1/\Lambda)}+o(\log N),\qquad
 t_{r,x}(\epsilon)\le
 \frac{\alpha\log N}{\log(1/\rho)}+o(\log N)
 \quad\text{for most starts}.
\]
Here most means all but $o(N)$ starts. The first estimate is attained to this order at a single choice
of $x$ for all these norms. The second also holds if $\Lambda=\rho$.
\end{proposition}
\begin{proof}
The upper bound for every start follows from the spectral estimate
and $\|\cdot\|_r\le\|\cdot\|_2$. For the lower bound choose an
extremal nonconstant unit eigenvector $\phi$ of $X$. A fixed
amount of its squared norm lies on the set $S$ of changed rows.
Indeed $X-Y$ is supported on $S\times S$ and
$|\langle\phi,(X-Y)\phi\rangle|\ge\Lambda-\rho-o(1)$.
At the largest such coordinate $|\phi(x)|^2\ge N^{-o(1)}$.
For even $t$ the centered diagonal is at least
$|\phi(x)|^2\|X-\Pi\|^t$ by spectral decomposition.
This proves the worst-start claim by testing even times an arbitrary
fixed fraction of $\log N$ earlier than the proposed centre.

For typical starts fix $\delta>0$ and round up
$t=(\alpha/\log(1/\rho)+\delta)\log N$. Write $\Delta=X-Y$.
Use
\[
 X^t-Y^t=\sum_{j=0}^{t-1} Y^j\Delta X^{t-1-j}.
\]
For $j\ge t-(\delta/2)\log N$ the row Euclidean norms are at
most $2\|Y-\Pi\|^j$, since $\Pi\Delta=0$. Even after summation
and multiplication by $N^\alpha$ this is $o(1)$, as is the
distance for $Y^t$. For earlier $j$ the row norm at $x$ is bounded
by $2Y^j(x,S)\|X-\Pi\|^{t-1-j}$, since each changed row has
Euclidean norm at most two and sum zero. The power of the norm
is $O(N^{-\eta})$ for some $\eta>0$ independent of $r$.
For fixed $C$ larger than $t/\log N$, the average of
$\sum_{j\le C\log N}Y^j(x,S)$ is at most $N^{-1+o(1)}$ by
stationarity. Outside $o(N)$ starts this sum is at most
$N^{-1+\eta/2}$. The earlier terms therefore cost $o(1)$ even
after multiplication by $N^\alpha$. Let $\delta$ decrease to
zero sufficiently slowly. The same good set works for all $r$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mix}]
Take $Y$ before and $X$ after the switches. The proposition gives
the upper estimates and, when $\Lambda(p)>\rho(p)$, the worst-start
lower bound. Uniformly in the start one has
\[
 (X^{2t})_{xx}\ge (P_{\rm tree}(p)^{2t})_{oo}
                   =\rho(p)^{2t}e^{-o(t)}.
\]
The inequality uses unique lifting of paths, retaining tree returns.
For the equality the root spectral measure sees the top in absolute
value. Otherwise transitivity gives a zero diagonal everywhere to
a nonzero spectral projection. Taking even moments proves the
assertion. At an even time a fixed small multiple of $\log N$
earlier than $\alpha\log N/\log(1/\rho(p))$, this diagonal lower
bound times $N^\alpha$ diverges, while centering costs at most one.
This proves the remaining lower bounds.
\end{proof}

\section{When minimal spectral radius forces minimal mixing}
\label{sec:tv}

We now resolve the prediction immediately preceding Problems (A) and
(B) in \cite[p.~8]{bl} in its stated reversible setting.
In fact we classify the implications between spectral minimality
and total variation mixing, even if many weights are tested.

For $p\in\mathcal P$ let $F_i\in(0,1)$ and $b>0$ solve
\begin{equation}\label{F}
 p_i=bF_i/(1-F_i^2),\qquad \sum_i F_i/(1+F_i)=1 .
\end{equation}
Existence and uniqueness follow as in \eqref{w}. Define
$\mathcal T(p)$ by $w_i(\mathcal T(p))=\sqrt{F_i}$,
or equivalently by normalizing the list $\sqrt{F_i}/(1-F_i)$.
This is a homeomorphism of $\mathcal P$, since one recovers
$p$ by squaring the critical weights and using \eqref{F}.
Its only fixed point is the uniform vector. Indeed $w_i(p)^2=F_i$
would make $w_i(p)/(1+w_i(p)^2)$ constant, and this function of
$w_i(p)$ is strictly increasing on $(0,1)$.
Write $h(p)$ for the Shannon entropy rate of the walk on the
coloured tree, in natural units. A sequence has minimal total
variation mixing at $p$ if for every $0<\epsilon<1$ the worst-start
time divided by $\log N$ tends to $1/h(p)$.

\begin{theorem}\label{twosets}
Let $K\subseteq J\subseteq\mathcal P$ be any two relatively closed
sets. There is one sequence of simple connected Schreier expanders
for which
\begin{enumerate}
 \item $R(p)$ holds exactly on $K$,
 \item total variation mixing at $p$ is minimal exactly when
 $\mathcal T(p)\in J$.
\end{enumerate}
More precisely, if $\mathcal T(p)\notin J$ then for some
$\delta_p>0$ the worst total variation distance tends to one
even at $\lfloor(1+\delta_p)\log N/h(p)\rfloor$.
\end{theorem}

Our delayed examples use cycles of fixed length. We make no
large-girth assertion here. Instead, for every delayed weight we
can find two starts with identical tree balls of radius $c_p\log N$
and total variation mixing times differing by at least
$c_p\log N$ at any fixed threshold in $(0,1)$, for all large $N$.
We prove this at the end of the section.

\begin{corollary}\label{bl-prediction}
For every nonuniform $p\in\mathcal P$ there are simple Schreier
expanders satisfying $R(p)$ on which the $p$-walk is strictly later
than its entropic time, for every fixed total variation threshold
in $(0,1)$.
\end{corollary}
Indeed take $K=J=\{p\}$. More generally, knowing $R(a)$ for every
$a$ in a set $S$ forces minimal mixing at $p$ if and only if
$\mathcal T(p)$ belongs to its relative closure. Necessity follows
from the same choice $K=J=\overline S$, and sufficiency from
\cite[Theorem~1 and Proposition~20]{bl} or the proof below.
The auxiliary vector in that work is exactly $\mathcal T(p)$.
Theorem~\ref{main} and Theorem~\ref{twosets} use different sequences.

\subsection{The information in a reduced word}

Use $F(z)=\prod_{i\in z}F_i$ for a word $z$,
$\ell_i=-\log F_i$ and $\ell(z)=-\log F(z)$.
In particular $\sum_{|z|=j}F(z)\le2$ over reduced words,
by the level calculation after \eqref{w}. The probability of
ever reaching $z$ from the tree root equals $F(z)$.
Indeed $\sum_i p_i(1-F_i)=b$, and
\[
 p_j/F_j+\sum_{i\ne j^*}p_i F_i=1
\]
by \eqref{F}. Thus the product along the path to a target is
harmonic away from it, is one there, and tends uniformly to
zero with distance. Stop on hitting the target or exiting an
increasing finite ball. This identifies the hitting probability.

The following bounded correction makes the information drift
exact. For nonempty suffixes $v$ of $z$ write $i(v)$ for their
first letter. Set
\[
 B(z)=\sum_{v\text{ nonempty suffix of }z}
 F(v)\frac{\ell_{i(v)}}{1+F_{i(v)}},\qquad
 \Phi(z)=\ell(z)-2B(z).
\]
The correction is bounded by a geometric series. For any outward
letter $i$ the increment is
\begin{equation}\label{increment}
 \Phi(zi)-\Phi(z)=
 \frac{1-F_i}{1+F_i}\ell_i+2(1-F_i)B(z)>0,
\end{equation}
since $B(zi)=F_i(B(z)+\ell_i/(1+F_i))$.
At a nonempty word ending in $j$, the actual inward increment
in place of this expression for $i=j^*$ reduces the proposed
mean by $2p_j(1-F_j^2)B(z)/F_j=2bB(z)$.
At the empty word $B=0$. Thus on the entire tree the mean
increment is
\[
 h=\sum_i p_i\frac{1-F_i}{1+F_i}\ell_i.
\]
Increments are bounded, so for the tree walk $Z_t$ one has
$\ell(Z_t)=ht+o(t)$ in probability, with exponential error
probability at any fixed linear tolerance, by Azuma's inequality.
The entropy of $Z_t$ lies between $\mathbb E\ell(Z_t)$
and $\mathbb E\ell(Z_t)+\log(2t+2)$. Use the hitting bound for
the former and nonnegativity of relative entropy against normalized
$F$ on words through length $t$ for the latter.
In particular $h=h(p)$.
Words with $\ell(z)\le(h+\eta)t$ through level $t$ number at
most $2(t+1)e^{(h+\eta)t}$. Unique projection of each word to
any Schreier graph gives the universal lower bound for mixing
at $(1-o(1))\log N/h$ in the sense of fixed smaller multiples.

\subsection{An upper bound using only small sets}

Suppose that for $a=\mathcal T(p)$ and every $\eta>0$
\begin{equation}\label{small}
 \limsup_{N\to\infty}\max_{|U|\le N^{1-\eta}}
 \|P_G(a)_{U,U}\|\le\rho(a).
\end{equation}
Assume also a fixed absolute spectral gap for $P_G(p)$.
We prove that total variation mixing at $p$ is minimal.
In particular $R(a)$ suffices, since projection onto constants
costs at most $|U|/N$ in the quadratic form and positive
weights compare both $I-P$ and $I+P$ by the edge square formulas.
This recovers the reversible conclusion of \cite[Theorem~1]{bl}.
We include the details of the weakening since the old modes of
a growing base graph will be present below.

Fix a small $\xi>0$ and write $Q=P_G(a)$, $\rho_*=\rho(a)$.
For any fixed large block length $m$, take the tree law of $Z_m$
conditioned on $\ell(Z_m)\ge(h-\xi)m$ and project from each
start. The resulting matrix $U$ is a convex combination of
permutations. The probability of a retained word before conditioning
is at most
\[
 F(z)\le e^{-(h-\xi)m/2}\, w(a)(z).
\]
Here $w(a)(z)$ denotes the product of the critical letter weights
for $a$. The cost of conditioning is at most two for large $m$.

For some $\lambda>\rho_*$ and a fixed integer $D_0$ depending
on $\xi,p$, there is the entrywise domination
\begin{equation}\label{dom}
 U\le C e^{-(h-2\xi)m/2}\sum_{j=0}^{D_0 m}(Q/\lambda)^j.
\end{equation}
To verify it on the tree, the series of powers at $(o,z)$
equals its diagonal value times the product along $z$ of the
single-edge first-hit generating functions at discount $1/\lambda$,
by splitting at first visits. As $\lambda\downarrow\rho_*$
these single-edge factors tend to the critical $w_i(a)$.
Indeed, the power series is $\lambda$ times the resolvent
$(\lambda I-P_{\rm tree}(a))^{-1}$, so they give the same ratios.
The limiting resolvent restricted to a finite subtree is
the inverse of the form in Lemma~\ref{energytest}, with scalar
factor $1/a_0$ where $a_0$ is the parameter $a$ in \eqref{w}
for this walk. This follows by maximizing
$2\langle g,f\rangle-\langle f,(\lambda I-P_{\rm tree}(a)) f\rangle$
over finitely supported $f$ for each finitely supported $g$, then
letting $\lambda$ decrease and using the taper in that lemma.
The root and one-edge form has covariance with diagonal one and
off-diagonal $w_i(a)$, before the common scalar. Thus choose
$\lambda$ so that every factor is at least $e^{-\xi/2}w_i(a)$.
The tail beyond $D_0m$ is $O((\rho_*/\lambda)^{D_0m})$ by
the tree norm, negligible even for the smallest product through
length $m$ if $D_0$ is large. Projection gives \eqref{dom}.

For every probability row $v$ we consequently have, for fixed
$m$ and all sufficiently large $N$,
\[
 \|v U\|_2\le e^{-(h-3\xi)m/2}\|v\|_2+N^{-1/2+\eta}.
\]
Indeed split off entries at most $N^{-1+2\eta}$, of total squared
norm at most $N^{-1+2\eta}$, and use contraction there. The
remaining support has size at most $N^{1-2\eta}$. Its
$D_0m$-neighborhood has size at most $N^{1-\eta}$, so the powers
in \eqref{dom} on this part can be computed inside a principal
matrix of norm at most $(\lambda+\rho_*)/2$ by \eqref{small}.
The geometric sum is bounded, and the constant is absorbed by
choosing $m$ large.

Now partition the trajectory into independent blocks. At each
block use the conditioned kernel $U$ or its complementary
conditioned kernel, the latter also doubly stochastic. With
probability tending to one at least a $1-\xi$ fraction of the
blocks are of the first kind, for fixed sufficiently large $m$.
Conditional on the sequence of kinds, the preceding estimate
and contraction bound the row norm by
$e^{-(h-3\xi)m l/2}+C N^{-1/2+\eta}$ after $l$ good blocks.
For any fixed $\delta>0$, by time $(1+\delta/2)\log N/h$,
rounding down to blocks and taking $\xi$ small, the first term
is $o(N^{-1/2})$ on this event. The gap of $P_G(p)$ removes
the factor $N^\eta$ by time $(1+\delta)\log N/h$ for small enough
$\eta$. Use $\sqrt N$ times the centered Euclidean norm to bound
total variation there and the probability of the exceptional
event for the rest. This proves the upper assertion.

\subsection{A tree with cycles at selected words}

Fix a target $p$ with $\mathcal T(p)\notin J$ and use $F,\Phi,h$
for this $p$. Use $X=\overline{w(J)}$ in the compact cube.
From \eqref{affinity} with $v_i=\sqrt{F_i}$ there is $\gamma>0$
such that the bad words of length $j$, defined here by
\[
 \sup_{w\in X}w(z)^2> e^{-\gamma j}F(z),
\]
have total $F$-weight at most $C e^{-c j}$. We decreased the exponent
to absorb the number of letter counts. For $J$ empty no word is bad.
Call a vertex eligible if none of its suffixes of length at least
$j_0$ are bad. The constant $j_0$ will be chosen large, then a
larger integer $D$ will be fixed.

Process the rooted tree in order of depth. Mark an eligible vertex
if there is no marked ancestor at distance at most $D$. Under
each mark select two descendants exactly $D$ levels further down,
in different first branches. Join them by one edge, called a chord,
deleting at each endpoint the entire forward branch of the port
used for this edge. Continue on the remaining tree vertices.
The labels of vertices are always the original tree words.
An earlier modification cannot obstruct the two required descendants
since no mark occurs within $D$ levels above a new mark on its ray.
Any two chord endpoints are at tree distance at least $D$.
For incomparable marks the connecting tree path passes through both
marks. Comparable distinct marks differ in depth by more than $D$,
and endpoints from the same mark are $2D$ apart.

Here is the choice of descendant words. Choose distinct allowed
first letters $i,j$ and a letter $l$ other than $i^*,j^*$.
Use the prefixes $ilj$ and $jli$, followed by the same reduced
continuation starting with $l$. Choose the continuation by a fixed
periodic reduced string containing every letter, after a bounded
connecting word. Such a string is obtained by cyclically listing
all letters and inserting, when needed, a letter avoiding the two
forbidden transitions. At the two endpoints use any colour and its
inverse both avoiding the parent port. There is such a pair since
both parent ports have the same label and $d\ge3$.
The full words have the same multiset of letters. Their $\Phi$
values differ by $O(e^{-c'D})$, since all but the last few terms
in the suffix sum agree and $\max_i F_i<1$. In particular at a
chord endpoint the expected increment of $\Phi$ is at most
$h-\zeta$ for a fixed $\zeta>0$ by \eqref{increment}, taking $D$
large. At all other vertices it is $h$.

\begin{lemma}\label{protected}
The resulting infinite graph has norm $\rho(a)$ at every $a\in J$.
The upper bound holds also for a finite truncation completed by
fresh trees, keeping any initial set of whole chords.
\end{lemma}
\begin{proof}
Take $w=w(a)$. Before adding chord terms, the form
\eqref{energy} on the remaining tree is the root square plus the
edge squares. Denote it by $E_0$. Let $S$ consist of both endpoints
of all chords. We prove
\begin{equation}\label{trace}
 \sum_{z\in S}f_z^2\le(1+o_D(1)) E_0(f)
\end{equation}
uniformly in $a$, with $j_0$ fixed.
Use the Euclidean energy coordinates preceding \eqref{level}.
For each endpoint keep first the coefficients of ancestors at
distance less than $D/3$. These rows have disjoint supports by
tree separation. Their squared row norms are at most one
by telescoping the edge variances. For the other coefficients
sum the operator norms for each integer distance $j\ge D/3$.
At fixed $j$ the columns have disjoint supports, so the squared
operator norm is at most the maximum over $u$ of
\[
 \sum_{z\in S:\, u\preceq z,\ |z|-|u|=j} w(u,z)^2 .
\]

For $D/3\le j<D$ the mark of $z$ must be the ancestor of $u$
at distance $D-j$. There are at most two terms, each
$O(e^{-c_d j})$ by the prescribed common periodic ending.
This estimate is uniform because the product of all the letter
weights is bounded away from one on the compact parameter surface.
For $j\ge D$ first go to a mark at distance $j-D$.
The sum of the squared products to such marks is at most
$2e^{-\gamma(j-D)}$ for $j-D\ge j_0$, by eligibility and the
level sum bound for $F$. Otherwise it is at most two.
The last $D$ steps contribute at most $C e^{-c_d D}$ from each
mark. Taking square roots and summing proves \eqref{trace}
on finitely supported tests. This use of infinitely many rows
is justified also by restriction to arbitrary finite subsets.

Each chord adds a form bounded below by minus one half the sum
of its endpoint squares. Thus the total form is nonnegative for
large $D$, proving the upper bound. The tree gives the opposite
bound by lifting returns.
\end{proof}

\paragraph{A gap for every weight.}
The tree paths of length $2D$ between the endpoints of the respective
chords lie in disjoint blocks. A cycle must contain a chord and
its entire tree path. Removing any edge of that path splits the
tree into two parts with only that chord crossing besides the
removed edge. Thus deleting one chord per complete cycle leaves
a forest. The number of cycles in a finite set $U$ is at most
$|U|/(2D+1)$, so the boundary argument after Proposition~\ref{core}
gives a uniform norm bound $1-c_d\min_i a_i$ for every walk
with weights $a\in\mathcal P$, whether protected or not.

\paragraph{Most of the walk fits in an exponentially smaller set.}
We show that for some $b>0$ and all sufficiently large $t$, there is
a set of size at most $\exp((h-b)t)$ containing $X_t$ with probability
at least $1-e^{-bt}$. Here $X$ is the walk on the modified infinite tree
from the root. The resulting conclusion for total variation holds at
every fixed accuracy.

Put $\sigma=1-c_d\min_i p_i$ from the uniform gap above. Choose $v>0$ so small that $\sigma(d-1)^{v/2}<1$.
Since the operator norm is at most $\sigma$, Cauchy--Schwarz and
the number of words at depth below $vt$ give
\[
 \mathbb P(|X_t|<vt)\le C (d-1)^{vt/2}\sigma^t .
\]
The bars denote word length in the surviving tree. Every chord has equal
depth at its two endpoints, so $|X_t|\le t$.

Let $\mathcal R_t$ be the reduced words of length in $[vt,t]$ with at
most $vt/4$ eligible nonempty prefixes. For $j_0$ sufficiently large,
there is $b_0>0$ such that
\begin{equation}\label{eq:rare-prefixes}
 \sum_{z\in\mathcal R_t}F(z)\le e^{-b_0t}.
\end{equation}
Indeed each ineligible prefix ends in a bad interval of length at least $j_0$.
There are at least $3vt/4$ distinct such right endpoints.
Greedily select a longest interval and discard all intervals meeting it,
repeating until none remain. An interval of length $l$ removes
only intervals contained in its enlargement by $l-1$ places at either
end. Thus the selected disjoint intervals have total length at least
$vt/4$. By the affinity estimate the sum of $F$ over bad blocks of
length $l$ is at most $C e^{-c l}$. For any fixed list of $j$ disjoint
intervals the sum of $F$ over words of a fixed length bad on these
intervals is at most $2^{j+1} C^j e^{-cvt/4}$, by summing separately
over the free and constrained blocks and dropping the reduction
conditions at their boundaries. There are at most
$\binom tj^2$ lists, by recording left and right endpoints, and
$j\le t/j_0$. Since $\binom tj\le(et/j)^j$, taking $j_0$ large
proves \eqref{eq:rare-prefixes} even after summing over lengths.
This choice precedes that of $D$.

Write $M_t$ and $Q_t$ for the numbers of visits at times $0,\ldots,t-1$
to marks and to chord endpoints, respectively.
Every marked proper prefix of $X_t$ must have been visited.
In fact, a chord entering its descendant cone from outside would
have to originate from an earlier mark at distance at most $D$
above it, contrary to the marking rule. Each eligible prefix lies at
or within $D$ levels below a marked prefix. Thus if
$M_t<\eta t$ and $|X_t|\ge vt$, where $\eta=v/(8(D+1))$,
then $X_t\in\mathcal R_t$ for large $t$. The possible mark at
the endpoint increases the count by at most one.

There exists $a>0$ such that
\[
 \mathbb P(M_t\ge\eta t,\ Q_t<a t)\le e^{-a t}.
\]
To see this, from each mark fix a downward path of length $D$ ending
at one of its chord endpoints. For $0\le j<t-D$ let $Y_j$ indicate
that the walk is at a mark at time $j$ and follows this prescribed
path for the next $D$ steps. With $\mathcal F_j$ the history through
$j$ we have
\[
 \mathbb E(Y_j\mid\mathcal F_j)\ge
 (\min_i p_i)^D\mathbf1_{\{X_j\text{ is marked}\}},
 \qquad \sum_j Y_j\le Q_t .
\]
On each residue class of $j$ modulo $D$, the variables
$Y_j-\mathbb E(Y_j\mid\mathcal F_j)$ are bounded martingale
differences, since $Y_j$ is known at time $j+D$. Apply Azuma's
inequality to each of these $D$ sums at a fixed sufficiently small
multiple of $t$, and use a union bound. At most $D$ visits at
the end were omitted. Decreasing $a$ gives the assertion.

The increments of $\Phi$ are uniformly bounded, and the conditional
drift is at most $h-\kappa$ at chord endpoints and at most $h$
elsewhere, for some $\kappa>0$. Since $\ell-\Phi$ is bounded,
for each fixed $\zeta>0$ another application of Azuma's inequality gives
\[
 \mathbb P\big(\ell(X_t)>ht-\kappa Q_t+\zeta t\big)
 \le e^{-c_\zeta t}.
\]
Choose $0<\zeta<\min(\kappa a,b_0)/3$.
Outside an event of exponentially small probability, either
$\ell(X_t)\le(h-2\zeta)t$ or $X_t\in\mathcal R_t$ and
$\ell(X_t)\le(h+\zeta)t$. The first alternative allows at most
$(2t+1)e^{(h-2\zeta)t}$ words, since $F=e^{-\ell}$ and the sum of
$F$ through level $t$ is at most $2t+1$. The second allows at most
$e^{(h+\zeta-b_0)t}$ words by \eqref{eq:rare-prefixes}.
This proves the asserted concentration.

\paragraph{After transfer to a finite graph.}
Suppose the modified ball is retained for the first
$t=\lfloor c\log N\rfloor$ steps. Run the chain for a further
$m=\lfloor (1+\delta)\log N/h\rfloor-t$ steps, where $c<1/h$
and $0<\delta<bc/3$. The endpoint is a function of $X_t$ and an
independent free reduced word $Z_m$, by cancellation of inverse
permutations. On the free tree the bounded increments of $\Phi$ have
drift exactly $h$, so for any $\xi>0$, $Z_m$ lies with probability
tending to one in a set of at most $e^{(h+\xi)m}$ words, by the same
martingale and counting argument. Take $\xi$ so small that
$\xi(1+\delta)/h<bc/3$. The finite endpoint then lies with probability
tending to one in a set of size at most
\[
 \exp((h-b)t+(h+\xi)m)\le N^{1-bc/3+o(1)} .
\]
Its total variation distance from uniform therefore tends to one.

\subsection{Simultaneous finite realization}

We complete the proof of Theorem~\ref{twosets}.
Each choice of target works also on an open neighborhood of that
target, with the same marked tree. Keep the eligibility rule
fixed. For nearby $p'$ all single-letter ratios $F_i(p')/F_i(p)$
are within $e^{\pm c/2}$, where $c$ is the exponential rate in the
bad word estimate. Thus the estimate holds for the same bad words
with rate $c/2$. Choose $v$ using half the guaranteed gap at $p$,
and $j_0$ using this weaker rate from the outset. The chord drift
estimate persists by the geometric bound for the suffix series
uniformly on a small neighborhood. Take a countable collection
of these neighborhoods covering $\{p:\mathcal T(p)\notin J\}$,
with one fixed marking rule per neighborhood. We run each rule
afresh at each finite stage with an initial range of depths left
unmarked as specified below.

\paragraph{Old modes spread over fibres.}
Take the sequence of simple coloured graphs from Theorem~\ref{main}
for $K$ as bases $B_m$ of order $b_m$. At stage $m$ use an
$n_m$-sheeted random lift of $B_m$, with independent uniform
bijections above its edges and the inherited colours. Let $N=b_m n_m$,
and let $Y(a)$ be the walk on the lift at weights $a$.
For each fixed base, as the number of sheets grows, the norm on
the orthogonal complement of fibre constants is at most
$\rho(a)+o(1)$ uniformly in $a$, with high probability.
This is \cite[Theorem~2]{bc} for the sum of edge matrix units
times the corresponding independent permutation matrices and the
reverse terms. Its limiting graph is a union of universal trees.
A nonreversing cycle would give a nonempty reduced word in the
distinct edge generators equal to the identity. Use a finite
net for uniformity.

Choose the numbers of sheets large enough to make this error
at most $1/m$, with $b_m\le N^{1/m}$.
On the old space the nonconstant norm is $\lambda_{B_m}(a)$.
On any unit test supported on $U$ the squared projection onto
the entire old space is at most $|U|/n_m$ by Cauchy--Schwarz
inside the fibres. Thus \eqref{small} holds before changes at
every weight, including those outside $K$.

\paragraph{Installing many cycles in one ball.}
Put $c_* =1/(30\log d)$, $t=\lfloor c_*\log N\rfloor$ and
$R=\lceil\sqrt{\log N}\rceil$. Use the first $m$ marked trees,
or all of them if fewer. With probability tending to one for
each fixed stage there are that many disjoint induced tree balls
of radius $t+2R+3$, with no edges between them. Explore
simultaneously from distinct fixed vertices, including the boundary
edges. There are $M=O_d(m d^{t+2R+5})$ exposures. At each fresh
permutation entry the probability to meet an already discovered
vertex is at most $M/(n_m-M)$, giving total probability
$O(M^2/(n_m-M))$ of a collision. Enlarge $n_m$ as needed and fix
a realization satisfying both requirements, with $m=N^{o(1)}$.

In each ball install the prescribed chords whose endpoints are
at depth at most $t$. For a chord $x\to y$ of colour $i$ the
two branches to be deleted begin with $x\to u$ and $y\to v$
of colours $i,i^*$. Switch these two edges to $x\to y$ and
$v\to u$ of colour $i$, together with their reverses.
The deleted branches are disjoint as subtrees inside the ball,
and no later change is made in them. All new edges are simple.
The first $t$ steps from the centre follow the law on the
corresponding infinite modified tree, since no walk can reach the
external boundary and chords do not change depth. Here $c_*<1/h(p)$ for every target
since $h(p)\le\log d$.

To give the slow start a large tree ball, in each individual
construction suppress marking through depth $\lfloor vt/16\rfloor$,
then start the same greedy rule. Here $v$ is its own escape constant,
chosen uniformly on the assigned neighborhood. This leaves the
spectral estimates unchanged. In the counting argument, when
$M_t<\eta t$ we now have at most $vt/16+(D+1)(\eta t+1)<vt/4$
eligible nonempty prefixes for large $t$, which suffices for exactly
the same proof. The law through time $t$ agrees with this modified
prescription. The strict total variation delay follows for every
target in each neighborhood. The starting ball through depth
$\lfloor vt/16\rfloor$ is a tree.

\paragraph{Localizing a possible outlier.}
Write $X(a)$ for the modified walk, and $S$ for all switched
vertices, including the detached ends. The radius-$R$ neighborhood
$U$ of $S$ in the modified graph has size $O(m d^{t+R+4})\le N^{1/5}$
for large $m$. Inside it the central pieces embed in the completed
truncations of Lemma~\ref{protected}, and the detached pairs of
branches joined by supplementary edges embed in ordinary trees.
Indeed $R$ more steps stay strictly within the explored balls,
as every new edge connects vertices at equal depth. Thus the
restriction of $X(a)$ to $U$ has norm at most $\rho(a)$ for
$a\in J$, and at most $1-c_d\min_i a_i$ for every $a$.

Let $\theta(z)=(\pi/2)\min\{1,\operatorname{dist}(z,S)/R\}$,
$\chi=\cos\theta$ and $\psi=\sin\theta$. For $S$ empty take
$\chi=0,\psi=1$. For any unit vector $f$, suppressing $a$,
\begin{equation}\label{ims}
 \left|\langle f,X f\rangle-
 \langle\chi f,X\chi f\rangle-\langle\psi f,Y\psi f\rangle\right|
 \le \pi^2/(8R^2).
\end{equation}
Indeed $\psi$ vanishes on the changed vertices, and the multiplier
of each edge in the difference is
$1-\cos(\theta(z)-\theta(z'))\le\pi^2/(8R^2)$.
Use $\langle|f|,X|f|\rangle\le1$.

For a mean-zero $f$ the squared constant component of $\psi f$
is at most $|U|/N$. Since the two localized squared norms sum
to one, \eqref{ims} gives an absolute gap for every fixed $a$,
and an upper bound $\rho(a)+o(1)$ off constants at every $a\in K$.
This gives connected nonbipartite expanders after discarding an
initial segment. Conversely each nonconstant unit eigenvector of
the base, lifted and normalized, has squared mass at most $|S|/n_m$
on $S$. Its Rayleigh quotient changes by at most $2|S|/n_m=o(1)$.
Thus all nonconstant base norm lower bounds survive. In particular
$R(a)$ holds exactly on $K$, by Theorem~\ref{main}.

Finally for a unit test $f$ supported on at most $N^{1-\eta}$
points, so is $\psi f$. For $a\in J$ the first localized form has
norm bound $\rho(a)$, and for the second the cost of old modes is
$O(N^{1-\eta}/n_m)=o(1)$. This gives \eqref{small} on $J$.
This proves minimal total variation mixing at all the required
weights. Conversely, at the remaining weights we have the strict
delay from the centre of the corresponding modified ball.

\paragraph{Two starts with the same view.}
Before switching, every fixed weight has minimal mixing by
\eqref{small} and the gap. For all but $o(N)$ starts the chance
under $Y$ to hit $S$ by time $C\log N$ is $o(1)$ at fixed $C$,
since the mean number of visits is $O(|S|\log N/N)$.
Couple the two walks until the first such visit.
For any one fixed delayed weight and threshold, almost all starts
therefore mix by $(1+o(1))\log N/h(p)$, using a smaller
threshold before switching. Indeed the coupling error is $o(1)$
uniformly over the indicated times at these starts. The universal
tree lower bound gives the reverse inequality to this order.
Almost all starts also have tree balls of radius $t$ before
switching. This can be included in choosing the random lifts by
the same exposure estimate for a uniform root and Markov's
inequality. The number within distance $t$ of the switches
in the original graph is at most $O(|S|d^t)=o(N)$.
Hence one such fast start retains its tree ball. Coloured tree
balls of the same radius are isomorphic, giving the stated
linear separation and finishing the proof of
Theorem~\ref{twosets}.\hfill$\square$

\paragraph{Scope.}
The construction does not impose transitivity. Prescribing the
spectral and mixing sets simultaneously here uses graph orders
along a subsequence. In contrast, the spectral classification
by itself is available at every sufficiently large even order.
The step probabilities are fixed as the order tends to infinity.
The constants in the delay are not uniform as the weight tends
to the uniform vector.
\section{Which spectral test governs each norm?}\label{sec:all}

There is a continuum of auxiliary walks between the one in
Section~\ref{sec:tv} and the original one. We give a single sequence
realizing all the corresponding mixing decisions. In particular the
distinction between the original weight and the one testing it
persists for every fixed exponent strictly below two.

For $1\le r\le2$ define $b=b_r$, $F_i=F_i(r)$, $\lambda_r$ and
$\mathcal T_r$ by
\begin{equation}\label{curve}
 p_i=b\frac{F_i}{1-F_i^2},\qquad
 \sum_i\frac{F_i^r}{1+F_i^r}=1,\qquad
 \lambda_r=b+\sum_i p_i F_i,\qquad
 w_i(\mathcal T_r(p))=F_i^{r/2}.
\end{equation}
For $r\ge2$ use $\lambda_r=\rho(p)$ and $\mathcal T_r(p)=p$.
Put
\[
 A_r(p)=\frac{1-1/r}{\log(1/\lambda_r)}\quad (r>1),
 \qquad A_1(p)=1/h(p).
\]
Minimal mixing at $(p,r)$ means that the worst time is
$(A_r(p)+o(1))\log N$ for each fixed threshold $\epsilon>0$
in $L^r$ for $r>1$, or $0<\epsilon<1$ in total variation at $r=1$.

\begin{theorem}\label{allnorm}
For any set of tests $S\subseteq\mathcal P$,
the assertions $R(a)$ for all $a\in S$ force minimal mixing at
$(p,r)$ on every sequence if and only if
\[
                  \mathcal T_r(p)\in\overline S ,
\]
where closure is relative to $\mathcal P$.

More precisely, for any two relatively closed subsets $K,J$ of $\mathcal P$ with $K\subseteq J$,
one sequence of connected simple Schreier expanders satisfies,
simultaneously for every fixed $p$ and $1\le r\le\infty$,
\[
 R(p)\ \Longleftrightarrow\ p\in K,\qquad
 \text{minimal mixing at }(p,r)\ \Longleftrightarrow\
                  \mathcal T_r(p)\in J.
\]
In every excluded case the worst time exceeds
$(A_r(p)+c_{p,r})\log N$ for each fixed threshold and all sufficiently large $N$.
For $r<2$ there are then two starts with identical coloured tree
balls of radius $c_{p,r}\log N$ and mixing times separated by at
least $c_{p,r}\log N$, decreasing the constant as necessary.
\end{theorem}

The first assertion is about implications valid on all sequences.
The second with $K\ne J$ shows how an individual sequence can
have minimal mixing without the auxiliary spectral condition.
We use a subsequence of orders. There is no uniform lower bound
on $c_{p,r}$ as the parameters vary.

\paragraph{The curve of weights.}
The equations have unique solutions as before. At fixed $p$,
$F_i$ is strictly decreasing in $b$, and
\[
 \frac{d}{db}\left(b+\sum_i p_i F_i\right)
 =1-\sum_i\frac{F_i^2}{1+F_i^2}.
\]
Thus for $1<r<2$, $b_2<b_r<b_1$ and
$\rho(p)=\lambda_2<\lambda_r<\lambda_1=1$.
Each $\mathcal T_r$ is a homeomorphism by reversing the equations.
At $r<2$ its only fixed point is the uniform vector. In fact,
putting $F_i=e^{-y_i}$, proportionality would require
$\sinh y_i/\sinh(ry_i/2)$ constant. This ratio increases strictly
on positive arguments since $u\coth u$ increases.
The parameters in \eqref{curve} depend smoothly on $(p,r)$ up to
both ends by implicit differentiation. At $r=1$ one obtains
$\lambda'_1=-h(p)$, so $A_r(p)$ is continuous there. Indeed
$b\,\partial_b F_i=-F_i(1-F_i^2)/(1+F_i^2)$ and
\[
 1-\sum_i\frac{F_i^2}{1+F_i^2}
 =\sum_i\frac{F_i(1-F_i)}{(1+F_i)(1+F_i^2)}
 =-b\,\partial_b\sum_i\frac{F_i}{1+F_i}
\]
at $b=b_1$. Differentiate the constraint in $r$ to get
$\lambda'_1=b_1\sum_i F_i\log F_i/(1+F_i)^2=-h(p)$.

\subsection{The fastest possible time}

Throughout this subsection $1<r<2$, $\alpha=1-1/r$, $r'=1/\alpha$,
$\lambda=\lambda_r$. Write $F(z)$ for the product of the $F_i$
along a reduced word. We need a positive function on the tree.
Set $C(o)=1$, $G(z)=F(z)^{r-1}$ and
\[
 C(zi)=F_i^{2-r}C(z)+B_i,\qquad
 B_i=\frac{1-F_i^2}{1+F_i^r},\qquad H(z)=G(z)C(z)
\]
on outward edges. Then $1\le C(z)\le C_*$ uniformly, since
$F_i^{2-r}<1$ and $F_i^{2-r}+B_i\ge1$.
Also
\begin{equation}\label{outward}
 F_i\le H(zi)/H(z)\le
 \frac{F_i+F_i^{r-1}}{1+F_i^r}<1,\qquad
 P_{\rm tree}(p)H=\lambda H .
\end{equation}
For the equality treat all letters as outward first.
The sum of $p_iH(zi)$ then equals
$(\lambda-b)H(z)+bG(z)$.
If $z$ ends in $j$, replacing the fictitious reverse child
by the parent adds
\[
 p_j\{(F_j^{-1}-F_j)H(z)
        -G(z)B_j(F_j^{-1}+F_j^{r-1})\}=b(H(z)-G(z)).
\]
This correction vanishes at the root.

Since $H^{r'}\le C_*^{r'}F^r$ and the level sums of $F^r$
are at most two, H\"older's inequality at time $t$ gives
\begin{equation}\label{treelow}
 \|P_{\rm tree}(p)^t(o,\cdot)\|_{\ell^r}
 \ge c\lambda^t(t+1)^{-1/r'} .
\end{equation}
All $\ell^r$ norms use counting measure. Projection onto any finite
Schreier graph only increases this uncentered norm by grouping
entries. Multiplying by $N^\alpha$ and subtracting one gives the
universal lower bound on time.

\paragraph{A local operator bound.}
Assume the small-set condition \eqref{small} at $a=\mathcal T_r(p)$
and an absolute gap at $p$. We show minimal mixing.
First, on the tree,
\[
 P_{\rm tree}(p)^m(o,z)\le \lambda^m F(z).
\]
Indeed $P_{\rm tree}(p)F=\lambda F-b\mathbf1_o$ by \eqref{curve},
so iterate from $F\ge\mathbf1_o$ and use symmetry.
This proves the matching tree exponential rate by summing the
$r$th powers through level $m$. Since the tree law is supported
on at most $d^m$ points, this also gives $A_r(p)\ge1/\log d$.

For $0\le j\le m$ put
\[
 W_s(j)=\sum_{|z|=j} w(a)(z)^s S_z ,
\]
with reduced words and the corresponding colour permutations.
The row and column sums of $W_2(j)$ are at most two.
Fix $\xi>0$ and $0<\eta<1/2$. As in the proof of \eqref{dom}, for fixed
large $m$ and then large $N$, on every row $u$ supported on at
most $N^{1-2\eta}$ points,
\[
 \|uW_1(j)\|_2\le C_\xi e^{\xi m}\|u\|_2 .
\]
Indeed a discounted resolvent at a fixed parameter just above
$\rho(a)$, stopped after $D_0m$ terms, dominates the word weights
up to $C_\xi e^{\xi m}$. All these paths stay inside the
$D_0m$-neighborhood of the support, where the principal matrix
has norm strictly below that parameter by \eqref{small}.
The bound is uniform in $j\le m$.

Put $\theta=2\alpha$. For a nonnegative row $u$, entrywise
H\"older gives
\[
 uW_{2/r}(j)\le
 (u^r W_2(j))^{1-\theta}
 (u^{r/2}W_1(j))^\theta .
\]
Indeed both the input power and the weight power agree. Taking
the $\ell^r$ norm and using $1/r=1-\theta+\theta/2$ gives
$\|uW_{2/r}(j)\|_r\le C_\xi e^{\xi m}\|u\|_r$ on such supports.
The tree estimate, projection and summation over $j$ therefore give
for every probability row $v$, writing $P=P_G(p)$,
\[
 \|vP^m\|_r\le(\lambda e^{2\xi})^m\|v\|_r
              +N^{-\alpha(1-2\eta)} .
\]
Here $m$ absorbs fixed and polynomial factors. The entries at most
$N^{-1+2\eta}$ cost the last term by contraction, and the remaining
support qualifies.

Iterate this estimate with $\xi$ small enough that at time
$(A_r(p)+\delta/2)\log N$ the norm is $O(N^{-\alpha(1-2\eta)})$
for any specified $\delta>0$, rounding down to blocks.
For the remaining $(\delta/2)\log N$ steps use
$\|P^j-\Pi\|_{r\to r}\le 2^{1-\theta}\gamma^{j\theta}$
by interpolation between one and two, with $\Pi$ uniform averaging
and $\gamma<1$ the absolute spectral bound off constants.
Taking $\eta$ sufficiently small gives vanishing density error.

\paragraph{From two to infinity.}
At $r=2$ use the same split directly on $P^m$. At fixed $m$ its
norm on small inputs is at most $(\rho(p)+o(1))^m$ by enlarging
the support to its $m$-neighborhood and using \eqref{small} at $p$.
This gives the $L^2$ upper bound by the same iteration.
For any finite symmetric stochastic matrix and $r\ge2$ one has
\begin{equation}\label{strip}
 D_r(x,\lceil 2\alpha t\rceil)
 \le D_2(x,t)\big(\max_y D_2(y,t)\big)^{2\alpha-1}
\end{equation}
for integer $t\ge1$, $\alpha=1-1/r$, with $D$ the density error. At two read this as equality.
For $r>2$ put $s=\lceil 2\alpha t\rceil$, $\beta=s-2\alpha t$ and
$M_x=\|P^t(I-\Pi)e_x\|_2$. On $0\le\Re z\le1$ interpolate
\[
 |P|^{(1+z)t+\beta}\operatorname{sgn}(P)^s(I-\Pi)e_x
\]
by spectral calculus, setting zero eigenvalue contributions to zero.
On the left the Euclidean norm is at most $M_x$. On the right
the maximum norm is at most $M_x\max_y M_y$ by moving
$|P|^t(I-\Pi)$ onto a coordinate test. Strip interpolation at
$1-2/r$ gives \eqref{strip} after multiplying by $N^\alpha$.
Thus \eqref{small} at $p$ and a gap suffice throughout this range.
The matching lower bound uses even tree returns as in Theorem~\ref{mix}.
Together with Section~\ref{sec:tv} this proves sufficiency for all
$r$ in Theorem~\ref{allnorm}, allowing relative closure by continuity.
\subsection{An exponential gain below two}

Fix $1<r<2$ and $\mathcal T_r(p)\notin J$. Use the marked tree
construction of Section~\ref{sec:tv} with the product $F(z)^r$
in place of the hitting probability $F(z)$ in the eligibility
test. Indeed the reference vector in \eqref{affinity} is now
$w(\mathcal T_r(p))=F^{r/2}$. Its squared products have the same
level sum bound. Therefore the proof of Lemma~\ref{protected}
applies unchanged, as does the counting proof of
\eqref{eq:rare-prefixes}, which now gives
\[
 \sum_{z\in\mathcal R_t} F(z)^r\le e^{-b_0 t}.
\]
We specify the choice of $v$ below, before $j_0$ and $D$.
Here and below we can leave the first $\lfloor vt/16\rfloor$
levels unmarked for an application at time $t$, as in
Section~\ref{sec:tv}.

Write $P$ for the walk on this infinite modified tree.
There is a fixed $\zeta>0$ such that
\[
 W(z)=PH(z)/(\lambda H(z))\ge
       1+\zeta\mathbf1_{\{z\text{ a chord endpoint}\}} .
\]
Indeed at a chord the two words have the same letter counts and
a common ending of length at least $D-3$. The recursion for $C$
multiplies differences on this ending by a factor at most
$(\max_i F_i^{2-r})^{D-3}$.
Thus the ratio of the two $H$ values tends uniformly to one as
$D$ grows, whereas each removed outward edge has ratio bounded
strictly below one by \eqref{outward}. Elsewhere equality holds.

Use the stochastic kernel
$\widetilde P(z,y)=P(z,y)H(y)/PH(z)$.
Every available transition has probability bounded below by a
fixed positive constant, by the two bounds on outward ratios and
the chord estimate. Write $\widetilde{\mathbb P}$ for this law
from the root and $\mu_t$ for the original row at time $t$.
For any terminal set $U$, multiplying the transitions gives
\begin{equation}\label{tilt}
 \sum_{z\in U}\mu_t(z)H(z)
 =\lambda^t\widetilde{\mathbb E}\left[
 \mathbf1_{\{X_t\in U\}}\prod_{j<t}W(X_j)\right]
 \ge\lambda^t\widetilde{\mathbb E}
 \left[\mathbf1_{\{X_t\in U\}}(1+\zeta)^{Q_t}\right],
\end{equation}
where $Q_t$ counts visits to chord endpoints before time $t$.

\paragraph{Shallow paths with few chord visits.}
Set $\Delta=2-r$, $M=\max_i\log(1/F_i)$.
The estimate
\[
 \sum_{|z|\le vt}H(z)^2\le
 2 C_*^2(t+1)\exp(\Delta Mvt)
\]
follows by writing $F^{2r-2}=F^r F^{-\Delta}$.
Split $P$ into surviving tree edges and chords. Their operator
norms are at most $\rho(p)$ and one, by restriction of the tree
and disjointness. If $Q_t\le at$ the path uses at most $at$
chords. Expand the product in these two matrices, retaining the
terms with at most that many chord factors. Nonnegativity,
Cauchy--Schwarz and the path version of \eqref{tilt} give
\[
 \widetilde{\mathbb P}(|X_t|\le vt,\ Q_t\le at)
 \le C_*\sqrt{2(t+1)}e^{\Delta Mvt/2}\lambda^{-t}
            \sum_{j\le at}\binom tj\rho(p)^{t-j}.
\]
Choose $v>0$ with $\Delta Mv/2<\log(\lambda/\rho(p))$.
After choosing $j_0$ and $D$ take $a>0$ small. The bound decays
exponentially since the extra rate in the sum beyond $\log\rho(p)$
is at most $a\log(e/a)+a\log(1/\rho(p))+o(1)$.

The forced-visit argument in Section~\ref{sec:tv} used only
a lower bound for each step probability and the depth rule for
marks. Apply it under $\widetilde{\mathbb P}$, decreasing $a$
further if necessary. Except on an event of exponentially small
probability, either $Q_t\ge at$ or $X_t\in\mathcal R_t$. Indeed
at depth at least $vt$, fewer than $vt/(8(D+1))$ visits to marks
force at most $vt/4$ eligible prefixes even after the initial
suppression. More visits force at least $at$ chord visits with
the required probability.

One alternative has probability at least $1/3$ for large $t$.
In the first case use \eqref{tilt} on all words through depth $t$,
where the $\ell^{r'}$ norm of $H$ is $O((t+1)^{1/r'})$.
In the second use it on $\mathcal R_t$, where that norm is at
most $C_*e^{-b_0 t/r'}$. In both cases H\"older gives, for some $g>0$,
\begin{equation}\label{gain}
                       \|\mu_t\|_r\ge\lambda^t e^{gt}.
\end{equation}

\paragraph{Permanence of the gain.}
For any probability row $\mu$ on a finite Schreier graph and every $l$,
\[
 \|\mu P_G(p)^l\|_r^r
 \ge\sum_x\mu(x)^r\|P_G(p)^l(x,\cdot)\|_r^r
 \ge\|\mu\|_r^r\|P_{\rm tree}(p)^l(o,\cdot)\|_r^r
\]
by positivity and projection. If the first $t=\lfloor c_*\log N\rfloor$
steps have the modified law, with $c_*=1/(30\log d)$, apply
\eqref{gain} and \eqref{treelow} before centering. The resulting
density error is at least
\[
 c N^\alpha\lambda^{t+l}e^{gt}(l+1)^{-1/r'}-1 .
\]
It diverges at $t+l=\lfloor(1+\delta)A_r(p)\log N\rfloor$
for $0<\alpha\delta<g c_*$. This proves a strict delay at every
fixed threshold.

\subsection{Simultaneous realization for all the norms}

We give the modifications to the finite realization in
Section~\ref{sec:tv}. First, one marking rule can serve every
member of any compact subset $B$ of
\[
 \{(p,r):p\in\mathcal P,\ 1\le r<2,\ \mathcal T_r(p)\notin J\}.
\]
Here are details to address the endpoints and the order of choices.
Take a common small $v>0$ with strict slack in the shallow-path
bounds, using the original gap estimate for $r=1$. The inequality
for $r>1$ has slack even at $r=1$ by continuity of $\lambda_r$
and $\rho(p)<1$. Choose finitely many tests from points of $B$ so
their neighborhoods cover $B$, as follows. Compare the reference
weights $F_i^r$ against $w(J)^2$ by \eqref{affinity}. For a nearby
target keep the original bad words. Their total weight still decays
exponentially by taking the one-letter ratios within $e^{\pm c/2}$
where $c$ is the original decay rate. This defines the neighborhoods.
Choose a common sufficiently large $j_0$ using these weaker rates.

Declare a vertex eligible if it passes \emph{at least one} of the
finitely many tests. A failure therefore fails each target's assigned
test, as required in the rare-prefix argument. In the trace proof
the bound on the sum to eligible descendants at distance $j\ge j_0$
becomes $2k e^{-\gamma j}$ with $k$ tests and their smallest exponent.
This does not affect the choice of a sufficiently large $D$.
Chord words are chosen independently of the target. As $r\downarrow1$
one has, uniformly on this compact set,
\[
 1\le C(z)\le\max_i B_i/(1-F_i^{2-r})=1+O(r-1).
\]
The equality at one and the derivative bound follow from the
displayed formulas. Thus the difference of the two endpoint ratios
from one is $O((r-1)\tau^{D-3})$ for a common $\tau<1$.
The relative decrease along a removed outward edge is at least
$(1-F_i)(1-F_i^{r-1})/(1+F_i^r)\ge c(r-1)$.
A common $D$ therefore works throughout $B$, using the original
$\Phi$ drift argument for total variation. Subsequent constants
in the delay may depend on the fixed pair. Use an increasing
compact exhaustion, for example by requiring the minimum weight,
$2-r$ and the distance of $\mathcal T_r(p)$ from $J$ each to be
at least $1/j$, ignoring the distance condition for empty $J$.
Any prescribed compact family fits in one member.

\paragraph{Forcing the remaining delays.}
For $p\notin J$ use also the finite cores of Proposition~\ref{core}
with protected set $J$, taking a countable subcover as in
Theorem~\ref{main}. At stage $m$ put the first $m$ cores and the
first $m$ marking rules into the lift of $B_m$ used in
Section~\ref{sec:tv}, or the whole list when shorter.
Reserve one extra tree ball for each vertex of each finite core,
and switch as in Lemma~\ref{plant}. At a fixed stage these extra
counts are fixed before the number of sheets is selected. We can
take their sum at most $N^{1/m}$. The simultaneous exploration
bound still tends to zero, and the switched neighborhood still
has size at most $N^{1/5}$. Its new parts embed in the completed
cores or in trees. Thus \eqref{ims} and the old-space estimates
give exactly the same conclusions, including the absolute gap,
$R$ precisely on $K$, and \eqref{small} on $J$.
This gives all required upper bounds.

For each $p\notin J$ a fixed finite test on a completed core has
Rayleigh quotient strictly above $\rho(p)$. It transfers to a
bounded set of vertices at every sufficiently late stage. After
subtracting its constant projection, the quotient still exceeds
$\rho(p)+2\epsilon_0$ for some $\epsilon_0>0$. Thus the spectral
projection off constants onto eigenvalues above $\rho(p)+\epsilon_0$
has a diagonal bounded below by a positive constant on at least
one of those vertices. Indeed for this projection $E$ and the original unit test $f$,
\[
 c(1-o(1))\le c\|(I-\Pi)f\|^2
 \le\|E(I-\Pi)f\|^2=\|Ef\|^2
 \le\sum_{x\in\operatorname{supp} f}E_{xx}
\]
by the Rayleigh quotient and Cauchy--Schwarz. The even centered return at that vertex is at least
$c(\rho(p)+\epsilon_0)^t$ for even $t$. This proves strict delay
for all $r\ge2$.

\paragraph{One fast start.}
Before the switches all the small-set bounds hold, giving minimal
times at every weight and norm. A single start can be chosen to
retain all these leading times for fixed $1\le r\le2$.
For each $j\le(\log N)^2$, condition the sequence of $j$ letters
on its counts. This gives at most $(j+1)^d$ doubly stochastic
kernels independent of $p$. Sum their probabilities of hitting the
switched set $S$ at time $j$ to bound the supremum over weights.
Averaging over starts and summing over $j$ gives
\[
 \frac1N\sum_x\sup_p \Pr_{Y(p),x}(\tau_S\le(\log N)^2)
 \le(1+(\log N)^2)^{d+1}|S|/N .
\]
Outside $o(N)$ starts the supremum is at most $N^{-2/3}$. Under
the coupling the density norm changes by at most
$2N^{1-1/r}N^{-2/3}=o(1)$ throughout this range. As before choose
such a start retaining a tree ball of radius $\lfloor c_*\log N\rfloor$.
For each compact family the centre of its patch provides the other
start. This proves the simultaneous claims of Theorem~\ref{allnorm}.
Taking $K=J=\overline S$ for the spectral tests in its first assertion
proves necessity.\hfill$\square$
\section{The exponent set and the observation radius}\label{sec:exponents}

\begin{corollary}\label{exponentset}
Fix a nonuniform $p\in\mathcal P$. Among sequences satisfying
$R(p)$, the sets of exponents $r\in[1,2]$ with minimal mixing at
$(p,r)$ are exactly the closed subsets of $[1,2]$ containing two.
Every exponent above two gives minimal mixing.
\end{corollary}
\begin{proof}
The map $r\mapsto\mathcal T_r(p)$ on $[1,2]$ is injective.
If the critical list were the same at two exponents, put
$y_i=-\log w_i$ for this common list. For unequal $y_i,y_j$ the
ratio $p_i/p_j=\sinh(2y_j/r)/\sinh(2y_i/r)$ varies strictly
monotonically, by the same $u\coth u$ argument. Equal coordinates
throughout would force uniformity. Thus for any such closed set
$E$ take $K=\{p\}$ and $J=\{\mathcal T_r(p):r\in E\}$ in
Theorem~\ref{allnorm}.

For necessity we have an absolute gap at $p$ and minimality from
two onwards. Let $r_i\to r$ be minimal exponents. From above the
conclusion follows by monotonicity of density norms, $2\,{\rm TV}=D_1$,
and continuity of $A_r$. From below assume $r>1$.
At time $(A_r+\delta/3)\log N$ the $L^{r_i}$ distance is at most
one for fixed sufficiently large $i$ and large $N$. After a further
$(\delta/3)\log N$ it is at most $N^{-c_\delta}$ by interpolation
of the gap as before, uniformly for $r_i$ bounded away from one.
Interpolation with $D_\infty\le N$ gives $D_r=o(1)$ by choosing
$i$ large enough. This works for every $\delta>0$. The universal
lower bounds prove closedness.
\end{proof}

For example, a rescaled Cantor set containing both endpoints is
possible. This refers to the leading constants at fixed exponents.
For uniform weights, $\mathcal T_r(p)=p$ throughout, so $R(p)$
forces the entire interval.

\begin{theorem}\label{radiusall}
Fix a nonuniform $p$ and consider sequences satisfying $R(p)$.
There are constants $c,C>0$ depending only on $p,d$ such that for
each fixed $r<2$ sufficiently close to two and $\Delta=2-r$:
\begin{enumerate}
 \item A ball of radius $\lceil C\Delta\log N\rceil$ suffices at
 every start to predict the $L^r$ time to bounded additive error
 for any fixed threshold. The predictor knows $N,p$ and the coloured
 ball. No rate in $R(p)$ is supplied.
 \item On a single such sequence two starts can have the same tree
 ball of radius $\lfloor c\Delta\log N\rfloor$ and time separation
 at least $c_{p,r}\log N$ for some $c_{p,r}>0$.
\end{enumerate}
More generally, for each fixed $\epsilon\in(0,1)$ one pair on that
sequence can separate all fixed exponents $1\le r\le2-\epsilon$
by a positive fraction of $\log N$, depending on $p,r,\epsilon$.
The common tree radius is at least $c\epsilon\log N$.
For these same two starts, for each fixed $C_0$ there is $a>0$ such
that uniformly for $2\le u\le\infty$ and $0\le t\le C_0\log N$,
\begin{equation}\label{agreement}
 D_u(x,t)=N^{1-1/u}\|P_{\rm tree}(p)^te_o\|_{\ell^u}
                   (1+O(N^{-a})).
\end{equation}
Here $x$ is either start and $a$ may depend on the pair's radius
coefficient. The graph size tends to infinity after the exponent
or the compact interval below two has been fixed.
\end{theorem}

\begin{proof}
Put $L=\log N$. For the lower bound apply Theorem~\ref{allnorm}
with $K=J=\{p\}$. In its countable construction also include one
rule for each compact family $\{p\}\times[1,2-2^{-j}]$, $j\ge1$.
We justify using $v=c_p2^{-j}$ in these rules. At $b_2$ the
function $b+\sum p_i F_i(b)$ has derivative zero and strictly
positive second derivative. Both partial derivatives in $b,r$
of $\sum F_i(b)^r/(1+F_i(b)^r)$ are strictly negative.
Therefore $b_r-b_2\asymp_p 2-r$ and
$\log(\lambda_r/\rho(p))\asymp_p(2-r)^2$ near two.
Since $M$ stays bounded, this choice of $v$ satisfies the strict
shallow-path inequality uniformly in each compact interval,
decreasing $c_p$ also for the total variation estimate and for
parameters away from two. Suppression through $vt/16$ in the
construction at $t=\lfloor c_*L\rfloor$ gives the required radius
by choosing $2^{-j}\le\epsilon$ within a factor two of $\epsilon$.
For a single exponent take $\epsilon=\Delta$.

\paragraph{The approximation.}
Write $X=P_G(p)$, $\rho=\rho(p)$, and let $B$ be its principal
matrix on the observed ball of radius $R$. Our estimate is
\[
                         N^{1-1/r}\|B^t e_x\|_{\ell^r}.
\]
For a tree ball we can instead use the full tree. We compare the
columns through $t\le C_0 L$ for fixed $C_0$. Take $R/L$ a fixed
positive constant up to rounding, small enough that the ball has
size $V\le N^{1/2}$. In the proof only, use scale
$s=\max(\rho,\|X-\Pi\|)+V/N=\rho+o(1)$. Then $\|B\|\le s$
since projection onto constants costs at most $V/N$ and $B$ is
nonnegative. The tree also has norm at most $s$.

Let $Z_t$ be a sum of $t$ fair signs. In the polynomial identity
$z^t=\mathbb E T_{|Z_t|}(z)$, $T_k(\cos y)=\cos(ky)$, retain
degrees through $R$. Applied to the scaled operators, the short
columns agree before centering, since they involve walks of at
most $R$ steps. The finite constant projection of this part costs
at most $N^{-(1-1/r)}e^{R\operatorname{arcosh}(1/s)}$ in counting
norm. This is $O(N^{-1/6})$ for $r\ge3/2$ and $R/L$ sufficiently
small.

Put $\theta=(1/r-1/2)_+$. Each centered column
$T_k(X/s)(I-\Pi)e_x$ has Euclidean norm at most one. It is
constant outside the ball of radius $k$ and has sum zero.
If that ball has size $V_k\le N/2$, its outside $\ell^1$ mass
is at most $\sqrt{V_k}$. For $r<2$ the outside $\ell^r$ norm
is therefore at most $\sqrt{V_k}(N-V_k)^{-(1-1/r)}\le V_k^\theta$.
Use direct norm comparison inside and on the whole graph for
$V_k>N/2$. For $B$ or the tree use support alone. Thus each
column costs at most $C_d d^{k\theta}$. By the sign tail bound
$\Pr(|Z_t|\ge k)\le2e^{-k^2/(2t)}$, obtained by the exponential
moment method, the discarded part costs at most
\[
 C_d\sum_{k>R}^t e^{-k^2/(2t)+k\theta\log d}
 \le C_d(t+1)e^{-R^2/(4t)}
 \qquad\text{if}\quad \theta\log d\le R/(4t).
\]
For $t=0$ no tail is present.

Both uncentered comparison columns have maximum entry at least
$\rho^t e^{-o(L)}$, uniformly through $C_0L$. Indeed a fixed even
tree return length $l$ has return probability with $l$th root
arbitrarily close to $\rho$ for large $l$ by transitivity. Concatenate
these returns inside the ball, padding by two-step returns at the
root. Projection retains them all. For odd times use the next even
return and the row sum bound. Let $l$ grow after the large-$N$
limit. Restore the factor $s^t$ in both errors. Since
$(s/\rho)^t=e^{o(L)}$, the estimates give relative
error $O(N^{-a})$ for some $a>0$. This proves \eqref{agreement}
by using a sufficiently small fixed fraction of the common tree radius.

For the upper time bound choose $C_0$ large enough that the
spectral estimate $\sqrt N\|X-\Pi\|^t$ tends to zero at time
$C_0L/2$. Then $R=\lceil C\Delta L\rceil$ with $C$ large enough
satisfies the tail condition, and $\Delta$ sufficiently small
ensures the earlier projection bound. The first estimated crossing
is accurate to bounded error. Indeed a fixed number of steps
contracts the centered $\ell^r$ norm by a factor less than $1/3$
by interpolation of the gap, uniformly for $3/2\le r\le2$.
Apply it at the true crossing and, backwards, from the preceding
time. The observed norms also decrease by substochasticity.
\end{proof}
\section{A transfer principle for finite actions}\label{sec:actions}

The proof by blocks also works without a tree, a formula for a
Green function or reversibility. Let $\mu$ be a finitely supported
probability law on a finitely generated group $\Gamma$. On finite
sets of size $N$ with a right action write $T_N(f)=\sum_g f(g)S_g$,
where the $S_g$ are the permutation matrices of the action.
Use $T(f)$ on the group itself and put $P_N=T_N(\mu)$,
$a_m=\mu^{*m}$. Fix $1<r\le2$ and $\alpha=1-1/r$.

\begin{theorem}\label{rd}
Suppose for fixed $k$ and $\sigma<1$ that
$\|P_N^k-\Pi\|_{2\to2}\le\sigma$ for all large $N$.
For each $\eta>0$ suppose along an unbounded sequence of integers
$m$ that
\begin{equation}\label{powertest}
 \limsup_{N\to\infty}\max_{|U|\le N^{1-\eta}}
 \|\mathbf1_U T_N(a_m^{r/2})\|_{2\to2}
 \le e^{o(m)}\|a_m\|_r^{r/2}.
\end{equation}
The powers inside $T_N$ are pointwise, and $\mathbf1_U$ restricts
input rows. Then the asymptotic R\'enyi entropy
\[
 h_r(\mu)=-\lim_{m\to\infty}\frac{\log\|a_m\|_r}{\alpha m}
\]
exists and is positive. From every start, uniformly, the $L^r$
mixing time at each fixed positive accuracy is
$(1+o(1))\log N/h_r(\mu)$.
\end{theorem}

\begin{proof}
As in the proof of permanence of the gain, nonnegative convolution
gives $\|a_{m+l}\|_r\ge\|a_m\|_r\|a_l\|_r$, proving existence
of the limit. Projection to a finite orbit only increases these
norms. At fixed $m$, using the gap and letting $N$ grow gives
$\|a_m\|_2\le\sigma^{\lfloor m/k\rfloor}$, so interpolation
with one proves positivity. The same projection and the triangle
inequality give the lower time bound uniformly in the start.

On an input $u\ge0$ supported on $U$, for $\theta=2\alpha$ we have
\[
 uP_N^m\le
 (u^r T_N(a_m^r))^{1-\theta}
 (u^{r/2} T_N(a_m^{r/2}))^\theta
\]
by H\"older as before, using only the second factor at two.
The first term inside parentheses has $\ell^1$ norm
$\|u\|_r^r\|a_m\|_r^r$ and the second has Euclidean norm at most
$e^{o(m)}\|u\|_r^{r/2}\|a_m\|_r^{r/2}$ by \eqref{powertest}
for sufficiently large $N$ at each chosen $m$, absorbing a factor two.
Consequently
$\|uP_N^m\|_r\le e^{o(m)}\|a_m\|_r\|u\|_r$.
Use this on the entries above $N^{-1+2\eta}$, with
$0<\eta<1/2$, and contraction on the rest. This is exactly the
block estimate of Section~\ref{sec:all} with exponential rate
$e^{-\alpha h_r(\mu)}$. Given a desired time margin, first choose
$\eta$ small for the final gap step and then a sufficiently large
fixed $m$ from the sequence. The iteration there applies with
$\gamma^j$ replaced by $\sigma^{\lfloor j/k\rfloor}$.
\end{proof}

\paragraph{A sufficient group hypothesis.}
Retain the fixed-block gap assumption of Theorem~\ref{rd}.
For rapid decay it suffices here that
$\|T(f)\|_{2\to2}\le C(1+R)^D\|f\|_2$ for nonnegative $f$
supported on the word ball of radius $R$. If for every fixed
such $f$ the left side of \eqref{powertest}, with $f$ in place
of $a_m^{r/2}$, is at most $\|T(f)\|_{2\to2}$, the theorem
applies since $R=O(m)$ and $\|a_m^{r/2}\|_2=\|a_m\|_r^{r/2}$.
Convergence of the nonconstant operator norms to the regular
norms implies this condition, as the constant mode costs at
most $N^{-\eta/2}\|f\|_1$ on the small input.
Under this convergence, regular spectral radius strictly below one
suffices for the gap by taking a large fixed power.
In the symmetric case the result at two gives the upper bound
for every $r\ge2$ by \eqref{strip}, and the regular norm $\rho$
gives the matching time $\alpha\log N/\log(1/\rho)$ by even
returns. Indeed $\|a_m\|_2^2$ is the return at $2m$, with
$2m$th root tending to $\rho$ by transitivity.

\paragraph{Comparison with earlier work.}
Bordenave and Lacoin \cite[Theorem~5]{bl} prove total variation
cutoff for actions under rapid decay and strong convergence.
Their Remark~5.1 also permits exceptional flat spaces in their
setting. Our proof uses the $r/2$ power of a fixed block law on
small input sets. The block length is fixed before sending the
graph size to infinity. The infinite-space entropy and operator
norm relations have their own literature \cite{gpt,as,yao}.
In particular \cite[Theorem~2.18]{yao} identifies the R\'enyi
rate via the convolution spectral radius for spaces with pair
rapid decay. The conclusion here concerns finite mixing times.

In the tree case the powered first-passage matrix and its Perron
equation already appear in Hueter and Lalley
\cite[Proposition~4, (29)--(30)]{hl} for free groups.
For uniform probabilities, $q=d-1$, \eqref{curve} gives
$F_i=q^{-1/r}$ and
$\lambda_r=(q^{1/r}+q^{1-1/r})/(q+1)$ for $1<r\le2$.
This agrees with the leading constants of Lubetzky and Peres
\cite[Proposition~6]{lp} on regular Ramanujan graphs.
Theorem~\ref{allnorm} reduces the finite test to one auxiliary
nearest-neighbour walk, and proves the converse by simultaneous
realization. The local polynomial argument of
Theorem~\ref{radiusall} uses the transmutation formula \cite{carne}.
Its scale comes from controlling the norm cost at each degree
and the matching delayed examples.

\noindent{\footnotesize Preprint generated by OpenAI Codex under
Mack Grenfell's direction. Independent AI reviews examined the arguments. Numerical checks
cover selected finite identities. No human verification or peer review is claimed.}
\end{document}